\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input glyphtounicode
  \usepackage[final,protrusion=true,expansion=true]{microtype}
\fi
\usepackage{amssymb,mathtools,booktabs,needspace}
\usepackage{xcolor}
\definecolor{inks}{RGB}{25,59,91}
\usepackage[unicode,colorlinks,linkcolor=inks,citecolor=inks,urlcolor=inks,
   bookmarksnumbered,pdfdisplaydoctitle=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Sb}{S^1_2}
\newcommand{\Rg}{R^{\log}}
\newcommand{\Kc}[2]{K_H(#1\mid #2)}
\newcommand{\axr}[1]{R(#1)}
\newcommand{\Ty}{T+\axr{y}}
\newcommand{\Tx}{T+\axr{x}}
\newcommand{\Prf}{\operatorname{Prf}}
\newcommand{\Con}{\operatorname{Con}}
\newcommand{\seen}{\operatorname{Seen}}
\newcommand{\nohit}{\operatorname{Absent}}
\newcommand{\ready}{\operatorname{Ready}}
\newcommand{\joincode}{\operatorname{Link}}
\newcommand{\pre}{\operatorname{Pre}}
\newcommand{\Bc}{B_0}
\newcommand{\Qtrial}[3]{Q_{#1}(#2,#3)}
\newcommand{\wc}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{\ulcorner #1\urcorner}
\newcommand{\bitstr}[2]{[#1]_{#2}}
\newcommand{\bstr}[1]{\{0,1\}^{#1}}
\newcommand{\leanname}[1]{{\normalfont\small\ttfamily #1}}
\newcommand{\num}[1]{\overline{#1}}
\newcommand{\Cfin}[2]{\operatorname{Con}_{#1}(#2)}
\newcommand{\mof}{m(t)}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={Conditional incompressibility and short proofs of finite consistency},
  pdfauthor={Tao Jiang},
  pdfsubject={A counterexample to the Kolmogorov Blindness conjecture of Hunter Monroe},
  pdfkeywords={Kolmogorov complexity, finite consistency, proof length, bounded arithmetic}}

\begin{document}
\title[Conditional incompressibility and finite consistency]
  {\large Conditional incompressibility and short proofs of finite consistency}
\author[Tao Jiang]{Tao Jiang\\
  \textit{\NoCaseChange{Institute of Computing Technology, Chinese Academy of Sciences (ICT, CAS)}}}
\date{January 2, 2027}
\thanks{\textcopyright~2027 Tao Jiang. \href{https://github.com/j2kevin18/monroe-kolmogorov-blindness/blob/main/LICENSE}{MIT + NO CLAUDE License (MITNC-1.0)}.}
\thanks{AI assistance. I am especially grateful to \emph{6.3~Astra} for
helping me develop the proof strategy, compare alternative arguments, and
examine the assumptions behind key steps. I also used OpenAI's ChatGPT
and Codex to refine the mathematical arguments, write and test the Lean
formalization, and draft and revise the manuscript.}
\begin{abstract}
Can a true incompressibility assertion about a string \(y\) give short
consistency proofs for a string \(x\) that remains incompressible given
\(y\)? We construct a sound finitely axiomatized sequential extension
of \(S^1_2\) for which this happens at infinitely many lengths. At each
such length one \(y\) works for a fraction tending to one of all targets
\(x\). In fact, adjoining the assertion about \(y\) proves the full
consistency of the extension by the assertion about \(x\). This refutes
Monroe's Kolmogorov Blindness conjecture in the presentation specified
here, using a nonempty auxiliary string. The construction
counts distinct refutable targets across all possible consequents of a
single implication. A residue of the final count turns any further
refutation into a short description of \(y\). The main theorem is
formalized in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

What does an axiom asserting that a string has no short description
tell us about other strings? Consider the
lexicographically first \(m\)-bit string \(y\) with no description shorter
than \(t\) bits. Every earlier word has a short description. Once those
descriptions have been found, the assertion about \(y\) says that the
first missing word will never change. A program that can detect a future
event may then use that event to print \(y\). If the program is short
enough, the assertion rules out the event.

Our question is how many different events one such assertion can rule
out. In the application an event is the discovery of a contradiction
from a second axiom, about a target \(x\) of the same length as \(y\).
A program searching for that particular
contradiction might have to contain \(x\), yet \(x\) must have no short
description even given \(y\). Our program waits for a specified
\emph{number} of targets to be refuted. It never receives \(x\).

\Needspace{7\baselineskip}
We construct one theory \(T\) such that, at infinitely many lengths
\(m\), a single \(m\)-bit helper \(y\) gives both
\[
       K_H(x\mid y)\ge g(m)
       \quad\text{and}\quad T+R(y)\vdash\Con(T+R(x))
\]
for almost all \(m\)-bit targets \(x\). Here \(R\) asserts
incompressibility at the threshold \(g\) defined below.

\subsection{Kolmogorov Blindness}
Fix an optimal plain description machine \(U\), a positive rational \(d\)
and, for nonempty conditions, a universal conditional machine \(H\).
As in \cite{Mon}, \(K\) denotes \emph{plain} complexity.
For a word \(w\) of length \(m\ge2\), put
\begin{equation}\label{eq:g}
 g(m)=\max\{0,\lceil m-d\log_2 m\rceil\},\quad
 w\in\Rg\ \Longleftrightarrow\ K_U(w)\ge g(m).
\end{equation}
Exclude shorter words from \(\Rg\). Write \(R(w)\) for the sentence \(w\in\Rg\).
Use one arithmetic formula with one numerical parameter throughout.
Write \(\Con(S)\) for the assertion that \(S\) has no proof of \(0=1\),
and \(\Cfin{S}{L}\) for its restriction to proofs of at most \(L\)
bits. Let \(\ell_S(\varphi)\) be the shortest \(S\)-proof length in
bits, or \(\infty\) if there is no proof.

Monroe's Kolmogorov Blindness conjecture
\cite[Conjecture~5.1, p.~22]{Mon} allows either \(y=\varepsilon\),
in which case no axiom is added, or \(y\in\Rg\cap\bstr{m}\).
The conjecture requires the bound for \emph{every} allowed \(y\).
We use the second choice. In this case it asks that for every sound, finitely
axiomatized, sequential \(S\supseteq\Sb\) there be a rational \(\eta>0\)
and a cutoff \(k\) such that, for each \(m>k\), some \(N_m\) works for
all \(x,y\in\Rg\cap\bstr{m}\) and \(L>N_m\) in
\begin{equation}\label{eq:kb}
 \ell_{S+R(y)}\bigl(\Cfin{S+R(x)}{L}\bigr)\le 2^{\eta L}
 \quad\Longrightarrow\quad \Kc{x}{y}<g(m).
\end{equation}
See also \cite[Conjecture~5.2]{Mon2}. The target is \(S+R(x)\) and
the proving theory is \(S+R(y)\). The reverse bound on \(\Kc{y}{x}\)
appears in the mutual condition of \cite[Theorem~5.3(2)]{Mon}, but
is absent from~\eqref{eq:kb}.

\begin{theorem}\label{thm:main}
Fix \(U,d\) and the arithmetic presentation of
Section~\ref{sec:arith}. There is a sound finitely axiomatized sequential
theory \(T\supseteq\Sb\) with the following property. For infinitely many
\(m\) there is a \(y\in\Rg\cap\bstr{m}\) such that for each \(H\) at least
\begin{equation}\label{eq:count}
                  2^m-2^{g(m)+1}+2
\end{equation}
distinct \(x\in\Rg\cap\bstr{m}\), all different from \(y\), satisfy
\begin{align}
 \Kc{x}{y}&\ge g(m),\label{eq:relative}\\
 \Ty&\vdash\Con(\Tx),\label{eq:transfer}\\
 \Tx&\nvdash R(y).\label{eq:asym}
\end{align}
The theory can be required to contain any prescribed finite list of
true arithmetic sentences. For the indicated \(m,y\) a constant
\(A_{m,y}\) can be chosen before \(H\) so that, for every such target
and every \(L\ge0\),
\begin{equation}\label{eq:cheap}
  \ell_{\Ty}\bigl(\Cfin{\Tx}{L}\bigr)
       \le A_{m,y}+O(\log_2(L+2)).
\end{equation}
The coefficient of the logarithm is fixed by the proof presentation.
\end{theorem}

\begin{cor}\label{cor:failure}
Monroe's Conjecture~5.1 \cite{Mon} fails for this proof presentation.
A nonempty auxiliary string suffices.
\end{cor}
\begin{proof}
Given \(\eta,k\), choose a length in Theorem~\ref{thm:main} above \(k\)
with \(m-g(m)\ge2\). The bound \eqref{eq:count} is positive.
Fix a corresponding pair \(x,y\). For every proposed \(N_m\) one can take
\(L>N_m\) large enough that the right side of \eqref{eq:cheap} is at
most \(2^{\eta L}\). Equation \eqref{eq:relative} contradicts the
conclusion of \eqref{eq:kb}.
\end{proof}

The fraction of targets in \eqref{eq:count} is at least
\(1-4m^{-d}\) for all sufficiently large selected \(m\). The choice of
\(y\) matters. Section~\ref{sec:columns} shows that for a fixed long
target, only a vanishing fraction of helpers can yield a proof of full
consistency. These two counts use opposite orders of quantification.

\subsection{Context and proof strategy}
Bienvenu, Romashchenko, Shen, Taveneaux and Vermeeren
\cite[preprint, \S3.3, Theorem~7 and Lemma~1]{BRSTV} used the
lexicographically first incompressible word to establish nontermination
of short programs in arithmetic. They also studied dependence between
random axioms \cite[preprint, \S3.6]{BRSTV}. Their first-word argument
leaves a specific issue here. A direct index for an \(m\)-bit target costs
\(m\) bits, whereas the available program must have length strictly below
\(g(m)\). Even a fixed additive overhead has to be paid.

Two devices address this issue. First we count refutations of theories
with an axiom \(R(z)\to f\), allowing \emph{all} formulas \(f\).
If \(R(z)\) is false then every such implication is true. An application of
the immunity of \(\Rg\) selects a true \(R(z)\) for which the count still
stays small. Second, we group the count into blocks large enough to pay
for the program overhead. A residue that recurs infinitely often ensures
that a single new target forces passage to the next block. The theory
can then use one arithmetic sentence \(F\) about these finite tests.
The quantifier over \(f\) is what allows us to use \(F\) itself as the
consequent.

Section~\ref{sec:proof} combines these arguments. Since \eqref{eq:transfer}
gives full consistency, we need no bound on proofs of a theory's own
finite consistency \cite[compare Theorem~3.1(2)]{Pud}.

\section{Arithmetic conventions}\label{sec:arith}

We use the language of bounded arithmetic \cite{Buss} with the
ordinary proof conventions of \cite[\S2]{Mon}. Overbars denote binary
numerals. We identify a word \(w\) with its index in length-lexicographic
order, starting at zero,
\[
          i(w)=2^{\wc{w}}+\operatorname{val}_2(w)-1 .
\]
Thus leading zeroes are preserved. We also write \(\num{w}\) for
\(\num{i(w)}\). The word indexed by \(p\) has length
\(\lambda(p)=\lfloor\log_2(p+1)\rfloor\).

\subsection{Proofs}
An axiom table is a finite list of formulas. Write \(S+A\) for the
table with \(A\) prepended to \(S\). We use classical first-order
Hilbert proofs with equality and references to earlier lines. Each
formula is written out. Tags, rule data, binary numerals and references
are charged to the proof. No length-dependent padding is used.
Write \(\code{S}\) for the code of the table \(S\) and \(S_a\) for the
table decoded from \(a\), with \(S_{\code{S}}=S\). Malformed codes have
fixed defaults.

Fix a single checker \(D(a,p)\) which accepts if \(p\) codes a proof of
\(0=1\) from \(S_a\). It parses the two lists, tests axiom membership,
checks local rules and references, and checks the last conclusion.
Each comparison and each indicated substitution can be checked by
scanning explicit syntax. There are at most linearly many lines and
each check takes polynomial time in the combined bit length. In
particular this bound is uniform in the table. Define
\[
        \Prf(a,p)\ \equiv\ \exists \tau\,\operatorname{Acc}_D(a,p,\tau)
\]
by the accepting computation of this polynomially clocked checker.
Here \(\tau\) can be the output certificate, with the computation
expressed inside \(\operatorname{Acc}_D\).
With \(a=\code{S}\), use the sentences
\begin{align}
  \Con(S)&\equiv\neg\exists p\,\Prf(\num a,p),\label{eq:full}\\
  \Cfin{S}{L}&\equiv\neg\exists p\,
   \bigl(\lambda(p)\le\num L\ \land\ \Prf(\num a,p)\bigr).\label{eq:finite}
\end{align}
Here \(\lambda(p)\le L\) abbreviates the bit-length test
\(\wc{p+1}_{\rm bin}\le L+1\). Choosing the very same computation
formula for the verifier and the proof predicate gives their equivalence
in \(\Sb\) by logic alone. In particular \(\Prf(a,p)\) has no
requirement about the truth of the entries of \(S_a\).

\subsection{Numerical tests}
Let \(\seen(w,s)\) say that by stage \(s\) one of the \(U\)-programs
of length less than \(g(\wc{w})\) has printed \(w\). At stage \(s\)
each program is simulated for \(s\) steps. Extend \(g\) to \(0,1\) by
\(g(i)=i\) there. Put
\begin{equation}\label{eq:rand}
    \nohit(w)\equiv\neg\exists s\,\seen(w,s),
    \qquad R(w)\equiv\bigl(\wc{w}\ge2\ \land\ \nohit(w)\bigr).
\end{equation}
In formulas with a word variable, its length is computed from its
index. To use a numeral only once in a formula \(P\), we may write
\(\exists v\,(\num{w}=v\land P(v))\) for its instance.

Take a finite true arithmetic base \(\Bc\) containing the fixed finite
axiomatization of \(\Sb\), Robinson arithmetic with order, and any
prescribed finite list of true sentences. The following are the only
elementary coding facts about the base that we need.

\begin{enumerate}
\item We represent each decidable test by the existence of a finite
accepting computation. For fixed numerical inputs on which the test
succeeds, \(\Bc\) proves the instance by checking the actual computation
step by step and introducing the existential witness. Equivalently, use a standard
\(\Sigma_1\) representation and the \(\Sigma_1\)-completeness of
Robinson arithmetic. A test of failure by a \emph{given finite stage}
is itself a decidable test. We represent its positive answer in exactly
the same way.
\item We take \(\Bc\) sequential in the sense of
\cite[preprint, p.~2, (SEQ)]{Jer}. For specificity, use the pairing
\(\langle a,b\rangle=(a+b)^2+a+1\) with total recursive projections
\(\pi_1,\pi_2\), and let \(\beta(v,i,w)\) express
\(v=\pi_1(\pi_2^i(w))\). Use the sequence extension sentence
\[
 \forall w,x,k\ \exists w'\ \forall i\le k\ \forall v\
 \bigl[\beta(v,i,w')\leftrightarrow
   ((i<k\land\beta(v,i,w))\lor(i=k\land v=x))\bigr]
\]
in the finite base. Prepend the first \(k\) entries of \(w\) in reverse order to
\(\langle x,0\rangle\) to obtain \(w'\). The number domain is the
whole domain.
\end{enumerate}

The cost of checking a concrete computation can depend on all its
inputs. We will hold them fixed as \(L\) varies.

\section{The first missing word}\label{sec:word}

We index the lengths \(m\) by the description threshold \(t\).

\begin{lemma}\label{lem:inverse}
There is a \(t_0\) such that for \(t\ge t_0\) the least
\(m=\mof\) with \(g(m)=t\) exists and
\begin{equation}\label{eq:width}
                  t+2\le \mof\le 2t.
\end{equation}
Bounded search computes \(\mof\) in this range.
\end{lemma}
\begin{proof}
For \(d=a/b\) with \(a,b\) positive integers, the test
\(j\le d\log_2 m\) is \(2^{bj}\le m^a\). Hence the integer
\(g(m)=\max\{0,m-\lfloor d\log_2m\rfloor\}\) is computable.
Its upward jumps are at most one. We have \(g(2t)\ge t\) for large
\(t\), so it takes the value \(t\) by \(2t\). Any \(m\) giving this
value has \(m\ge t\), whence \(\lfloor d\log_2m\rfloor\ge2\)
eventually.
\end{proof}

For \(t\ge t_0\) define
\[
 Y(t,s)=\min\nolimits_{\rm lex}\{w\in\bstr{\mof}:
                                    \neg\seen(w,s)\}.
\]
Only \(2^t-1\) programs have length below \(t\), so this minimum exists.
For fixed \(t\), the sequence is nondecreasing and stabilizes at
the first word \(Y_t\in\Rg\cap\bstr{\mof}\).
In particular,
\begin{equation}\label{eq:stable}
   y=Y(t,s),\quad \nohit(y)
       \quad\Longrightarrow\quad Y(t,v)=y\quad(v\ge s).
\end{equation}
Indeed, all earlier words have already been printed by stage \(s\).

\subsection{Deriving a fixed incompressibility assertion}
Consider the following partial computable decoder. On the binary word
of index \(\langle t,i(z)\rangle\), it waits for the least \(v\) with
\(\seen(z,v)\) and then returns \(Y(t,v)\). We only use inputs with
\(t\ge t_0\). By optimality of \(U\) there is a constant \(c\) such
that every output on this input has a \(U\)-description of length at
most \(\lambda(\langle t,i(z)\rangle)+c\).

Let \(\pre(y,z,t,s)\) be the finite test
\[
   t\ge t_0,\qquad \lambda(\langle t,i(z)\rangle)+c<t,\qquad
   \neg\seen(z,s),\qquad y=Y(t,s).
\]
The four conditions are conjoined. The last includes the length test.

\begin{lemma}\label{lem:J}
The following sentence \(J\) is true in the standard model:
\begin{equation}\label{eq:J}
 \forall y,z,t,s\,
  \bigl(\pre(y,z,t,s)\to(\nohit(y)\to\nohit(z))\bigr).
\end{equation}
Put \(B=\Bc+J\). For each fixed \(z\in\Rg\) and every sufficiently
large \(t\),
\begin{equation}\label{eq:access}
                   B+R(Y_t)\ \vdash\ R(z).
\end{equation}
\end{lemma}
\begin{proof}
If \(z\) is first seen at \(v\), the stage test gives \(v>s\). Under
\(\nohit(y)\), equation \eqref{eq:stable} gives \(Y(t,v)=y\). The
decoder therefore describes \(y\) in fewer than \(t\) bits, a
contradiction. This proves \eqref{eq:J}.

For fixed \(z\in\Rg\) the input length is \(O_z(\log(t+2))\).
Take \(t\) large enough for the strict length test, and \(s\)
with \(Y(t,s)=Y_t\). The base proves the true numerical instance
\(\pre(\num{Y_t},\num z,\num t,\num s)\), as well as the length test
for \(z\). Instantiating \(J\) proves \eqref{eq:access}.
\end{proof}

The choice of \(s\) is external. The proof checks the state at \(s\)
and uses \(R(Y_t)\) to reason about later stages. In particular \(B\)
is fixed before choosing \(z\).

\section{Counting refutable targets}\label{sec:count}

For a word \(z\), a target \(x\) and an arbitrary formula \(f\) consider
the finite table
\begin{equation}\label{eq:trial}
               \Qtrial{z}{x}{f}=B+(R(z)\to f)+R(x).
\end{equation}
The consequent \(f\) ranges over syntax without any truth restriction.
We even allow open formulas, interpreting truth of an axiom as truth
under every assignment.

For \(t\ge t_0\), put \(x\in\bstr{\mof}\) in \(E_z(t,s)\) if there are
codes of \(f,p\) with paired index at most \(s\) such that \(p\)
refutes \(\Qtrial{z}{x}{f}\). Give malformed formula codes a fixed
default. Write
\begin{equation}\label{eq:sets}
     E_z(t)=\bigcup_s E_z(t,s),\qquad c_z(t,s)=\#E_z(t,s).
\end{equation}
In particular \(c_z(t,s)\) counts distinct words. Duplicating a
refutation, or finding one for a second \(f\) at the same \(x\),
leaves the count unchanged. Each stage is computable, and the finite
sets increase to their union.

\begin{lemma}\label{lem:strongest}
For \(x\) of length \(\mof\),
\begin{equation}\label{eq:strongest}
       x\in E_z(t)
       \quad\Longleftrightarrow\quad
       B+\neg R(z)+R(x)\ \vdash\ 0=1 .
\end{equation}
\end{lemma}
\begin{proof}
For the forward direction use \(\neg R(z)\vdash R(z)\to f\) for
every \(f\), and replace each use of the latter formula in the proof.
For the reverse direction take \(f=\bot\), with
\(\neg R(z)\) written as \(R(z)\to\bot\).
\end{proof}

The searches may find proofs at different stages. The enumeration
in \eqref{eq:sets} accepts a refutation of any table \eqref{eq:trial}
without first translating the proof.

\begin{lemma}[Immunity]\label{lem:immune}
Every computably enumerable subset of \(\Rg\) is finite.
\end{lemma}
\begin{proof}
From an infinite enumeration of distinct words one could compute,
given \(n\), a word \(w\) of length at least \(n\) by waiting for one.
This gives a description of length \(O(\log(n+2))\), whereas
\(g(\wc w)\ge\wc w/2\) for sufficiently large \(n\). See also
\cite[footnote~4]{Mon} and \cite[Theorem~4]{Shen}.
\end{proof}

\begin{lemma}\label{lem:sparse}
There is a single \(z\in\Rg\) such that
\begin{equation}\label{eq:sparse}
                \#E_z(t)<2^t\qquad(t\ge t_0).
\end{equation}
\end{lemma}
\begin{proof}
If \(z\notin\Rg\), then every implication \(R(z)\to f\) is true.
The table \(B\) is sound by Lemma~\ref{lem:J}. Thus for any
\(x\in\Rg\) the table \eqref{eq:trial} is sound, and \(x\notin E_z(t)\).
Each member of \(E_z(t)\) must consequently be printed by one of the
\(2^t-1\) short programs. It follows that
\[
       \{z:\exists t\ge t_0\ \exists s\ [c_z(t,s)\ge2^t]\}
             \ \subseteq\ \Rg .
\]
The set on the left is computably enumerable and hence finite by
Lemma~\ref{lem:immune}. Choose \(z\in\Rg\) outside it, using the fact
that \(\Rg\) contains words at arbitrarily large lengths. For each
\(t\), the union in \eqref{eq:sets} is finite and attained at some stage,
giving \eqref{eq:sparse}.
\end{proof}

Fix such a \(z\) and abbreviate \(E_z(t,s)\), \(E_z(t)\) and
\(c_z(t,s)\) by \(E(t,s)\), \(E(t)\) and \(c(t,s)\). Write
\[
                  h_t=\#E(t)=\max_s c(t,s)<2^t.
\]
The soundness argument in Lemma~\ref{lem:sparse} was used only for
\(z\notin\Rg\). For the chosen \(z\in\Rg\), some of the tables being
searched are necessarily inconsistent.

\section{Paying for the description overhead}\label{sec:block}

We want a program to print the current first missing word when the
count passes a specified threshold. The threshold must fit into a
description of length strictly below \(t\), including all overhead.
An arbitrary integer below \(2^t\) may already cost \(t\) bits. We
will use multiples of a fixed power of two. The argument uses plain
descriptions, since the end of the input determines the width of its
last field.

\begin{lemma}\label{lem:cross}
There is an integer \(b\ge2\) such that, with \(M=2^b\), for all
\(t\ge t_0\) with \(t>b\), all stages \(s\) and all \(i\in\N\),
\begin{equation}\label{eq:cross}
        c(t,s)<Mi\le h_t
        \quad\Longrightarrow\quad
        \exists v\,\seen(Y(t,s),v).
\end{equation}
\end{lemma}
\begin{proof}
Use a single decoder on inputs of the form
\[
       0^e1\bitstr{i}{k},
       \qquad k\ge1,\quad 0\le i<2^k ,
\]
where the last field has exactly \(k\) bits, with leading zeros.
For each input the decoder computes \(b=2e+2\) and \(t=k+b\).
If \(t\ge t_0\), it waits for the first stage \(u\) with
\(c(t,u)\ge 2^b i\) and outputs \(Y(t,u)\).
The code for computing \(c\) is already fixed. In particular the same
decoder works for all \(e\).

Now take \(e\) to be an additive simulation overhead for this decoder
on \(U\), and fix \(b=2e+2\). If the premise of \eqref{eq:cross}
holds then \(Mi\le h_t<2^t\), so \(i\) fits in \(k=t-b\) bits. The
first such stage \(u\) exists and is larger than \(s\). If \(Y(t,s)\)
were never printed by any short program, it would equal \(Y(t,u)\)
by \eqref{eq:stable}. Its \(U\)-description would have length at most
\begin{equation}\label{eq:budget}
             \underbrace{(e+1)}_{\text{prefix}}
             +\underbrace{(t-b)}_{\text{index}}
             +\underbrace{e}_{\text{overhead}}
                  =t-1.
\end{equation}
This contradicts the assumed absence.
\end{proof}

Take the largest residue \(r\) of \(h_t\bmod M\) that occurs for
infinitely many \(t\). Since there are finitely many residues, we can
fix \(N\ge t_0\), \(N>b\), such that
\begin{equation}\label{eq:residue}
   h_t\bmod M\le r\quad(t\ge N),
   \quad h_t\bmod M=r\quad\text{for infinitely many }t.
\end{equation}

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:rise}
Suppose that \(t\ge N\), \(c(t,s)=Mj+r\), and a word
\(x\notin E(t,s)\) belongs to \(E(t)\). Then
\(\exists v\,\seen(Y(t,s),v)\).
\end{lemma}
\begin{proof}
The extra distinct word forces \(h_t>Mj+r\). Every integer strictly
between \(Mj+r\) and \(M(j+1)\) has residue greater than \(r\).
Thus \(h_t\ge M(j+1)\). Apply Lemma~\ref{lem:cross} with \(i=j+1\).
\end{proof}

For example, if \(M=16\) and \(r=3\), a count of \(35\) can grow
only if the final count is at least \(48\). It is immaterial whether
a stage has count exactly \(48\): the decoder waits for a count
\emph{at least} \(48\). No final count or instruction for computing
one is stored in the decoder.

\section{The theory and the proof of the main theorem}\label{sec:proof}

Let \(u\) code \((t,s,j,x,f)\), with \(x\) an index among the
\(m(t)\)-bit words and \(f\) given by its formula code. The following two relations are
decidable.
\begin{align}
 \ready(y,u)\quad&\Longleftrightarrow\quad
    \begin{aligned}[t]
      &t\ge N,\quad y=Y(t,s),\quad c(t,s)=Mj+r,\\
      &x\in\bstr{\mof}\setminus E(t,s),
    \end{aligned} \label{eq:ready}\\
 \joincode(u,a)\quad&\Longleftrightarrow\quad S_a=\Qtrial{z}{x}{f}.
 \label{eq:link}
\end{align}
In \eqref{eq:link} equality means equality of lists of formulas, in
order. In \eqref{eq:ready} only the finite stage \(s\) is inspected.

\begin{definition}\label{def:T}
Let \(F\) be the arithmetic sentence
\begin{equation}\label{eq:F}
 \begin{aligned}
 \forall y,u,a\ \bigl[\,\ready(y,u)&\ \to\ \joincode(u,a)\\
    &\ \to\ \bigl((\exists p\,\Prf(a,p))\to
                       \exists v\,\seen(y,v)\bigr)\,\bigr].
 \end{aligned}
\end{equation}
With \(B=\Bc+J\) as in Lemma~\ref{lem:J}, put
\begin{equation}\label{eq:T}
                 T=B+\bigl(R(z)\to F\bigr).
\end{equation}
\end{definition}

\begin{lemma}\label{lem:true}
The sentence \(F\) is true in \(\N\). The theory \(T\) is sound,
finitely axiomatized, sequential and extends \(\Sb\).
\end{lemma}
\begin{proof}
Take numerical values satisfying both tests in \eqref{eq:F}, and
suppose that \(p\) is a refutation from \(S_a\). By \eqref{eq:link}
the pair \(f,p\) registers \(x\) in \(E(t)\). By \eqref{eq:ready}
it was absent at stage \(s\), when the count was \(Mj+r\).
Lemma~\ref{lem:rise} gives \(\exists v\,\seen(y,v)\), proving \(F\).
Now use the truth of \(J\), the definition of \(\Bc\) and soundness
of the logical calculus.
\end{proof}

In \eqref{eq:F}, the test \(\joincode\) uses the fixed code of \(B\)
and reads \(f\) from \(u\). Thus we can finish writing \(F\) before
using its code as a numerical input.

\Needspace{17\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose \(t\ge N\) with \(h_t\bmod M=r\) large enough for
\eqref{eq:access} to hold for the fixed \(z\). There are infinitely
many choices. Put \(m=\mof\), \(j=\lfloor h_t/M\rfloor\), and
choose a stage \(s\) such that
\begin{equation}\label{eq:final}
             E(t,s)=E(t),\qquad Y(t,s)=Y_t=:y .
\end{equation}
Both searches stabilize, so a common stage exists. In particular
\(y\in\Rg\). By \eqref{eq:access} and \eqref{eq:T} we have
\begin{equation}\label{eq:obtain}
               \Ty\vdash R(z),\qquad \Ty\vdash F.
\end{equation}

\smallskip
\noindent\emph{Full consistency.}
Take any \(x\in\bstr{m}\setminus E(t)\). Use the numbers
\[
            u=\code{(t,s,j,x,F)},\qquad a=\code{\Tx}.
\]
Here the first corner brackets denote tuple coding. For these values
\(\ready(y,u)\) holds by \eqref{eq:final} and \(h_t=Mj+r\).
The second test holds by the literal identity
\[
                 \Qtrial{z}{x}{F}=\Tx .
\]
The base proves both closed tests. Instantiating the second conclusion
of \eqref{eq:obtain} at the displayed numbers gives
\begin{equation}\label{eq:inside}
      \Ty\vdash
       (\exists p\,\Prf(\num a,p))\ \to\ \exists v\,\seen(\num y,v).
\end{equation}
The consequent contradicts \(R(y)\). By \eqref{eq:full} this proves
\eqref{eq:transfer}. The proof variable \(p\) stays bound inside
\eqref{eq:inside}. Only the numerical inputs to the two finite tests
were fixed. In particular the object theory never needs to prove that
\(s\) is a final stage.

\smallskip
\noindent\emph{Randomness and asymmetry.}
By Lemma~\ref{lem:strongest} the theory
\[
                        D_x=B+\neg R(z)+R(x)
\]
is consistent. It proves all axioms of \(\Tx\). If \(x\notin\Rg\),
a concrete run of a short program would give a proof of
\(\exists v\,\seen(\num x,v)\) in \(\Bc\), contradicting consistency
of \(D_x\). If \(\Tx\vdash R(y)\), then \(D_x\vdash R(y)\), and
\eqref{eq:access} would give \(D_x\vdash R(z)\), again a contradiction.
This proves \eqref{eq:asym} and also excludes \(x=y\).

\smallskip
\noindent\emph{Counting the targets.}
At most \(2^t-1\) words have been removed in \(E(t)\). For every choice
of \(H\), at most \(2^t-1\) more can be outputs of conditional programs
shorter than \(t\) given \(y\). Thus the number left is at least
\[
            2^m-(2^t-1)-(2^t-1)=2^m-2^{t+1}+2 .
\]
Each remaining word satisfies \eqref{eq:relative}--\eqref{eq:asym}.
The unconditional randomness and the inequality \(x\ne y\) require
no additional deletions.

\smallskip
\noindent\emph{Proof lengths.}
For each \(m\)-bit \(x\notin E(t)\), fix a proof of
\eqref{eq:transfer}. From \(\neg\exists p\,\Prf(\num a,p)\), a fixed
logical derivation yields \eqref{eq:finite}. Only a fixed number of
occurrences of the binary term \(\num L\) vary. All other costs,
including the repeated occurrences of \(\num a\) and the references
to the fixed proof, are bounded independently of \(L\). Taking the
maximum of the fixed costs over this finite set of targets gives
\(A_{m,y}\) in \eqref{eq:cheap}. Neither this maximum nor the stage
in \eqref{eq:final} has to be computed from \(m\). Both are chosen
before \(H\).
\end{proof}

\Needspace{16\baselineskip}
\section{How many helpers can a target have?}\label{sec:columns}

Fix any sound finitely axiomatized theory \(S\) as in
Section~\ref{sec:arith}. At each length \(m\) consider the relation
\[
  W_m(y,x)\quad\Longleftrightarrow\quad
       S+R(y)\vdash\Con(S+R(x)),\qquad x,y\in\bstr m.
\]
This definition imposes no truth test on either index. For the theory
in Theorem~\ref{thm:main} some rows are almost full. The following
complementary bound holds for every column.

\begin{prop}\label{prop:column}
For all sufficiently large \(m\) and every \(x\in\bstr m\),
\begin{equation}\label{eq:column}
               \#\{y\in\bstr m: W_m(y,x)\}<2^{g(m)} .
\end{equation}
In particular the fraction of ordered pairs in \(W_m\) is less than
\(2^{g(m)-m}=O(m^{-d})\).
\end{prop}
\begin{proof}
Enumerate the \(x\) of length \(m\ge2\), over all \(m\), for which
proofs have appeared with at least \(2^{g(m)}\) distinct helpers.
This is an effective enumeration. At most \(2^{g(m)}-1\) helpers of
this length can fail the randomness condition, so one of these proofs
is from a sound theory. Its conclusion \(\Con(S+R(x))\) is true.
If \(x\notin\Rg\), a finite computation refutes \(R(x)\) in \(S\),
a contradiction. Thus the enumeration is contained in \(\Rg\).
Lemma~\ref{lem:immune} makes it finite. Summing the column bound over
all \(2^m\) targets gives the second statement.
\end{proof}

We can also bound the frequency of helpers like those in the main
theorem. Fix \(0<\alpha\le1\). If \(k\) helpers each give full
consistency proofs for at least \(\alpha 2^m\) targets, counting by
rows and then by columns gives
\[
             k\alpha 2^m\le \#W_m < 2^m 2^{g(m)}.
\]
Their fraction is therefore less than \(\alpha^{-1}2^{g(m)-m}\).
Theorem~\ref{thm:main} still gives such a row at infinitely many
lengths for each fixed \(\alpha<1\), however close to one.

The proposition concerns proofs of \emph{full} consistency. A proof at
a single finite bound \(L\) need not certify consistency of the target
theory. It would take a separate argument to obtain a density estimate for
pairs admitting short finite consistency proofs.

Theorem~\ref{thm:main} uses nonempty \(y\) and the one-sided bound
\(\Kc{x}{y}\ge g(m)\). It leaves open the case of no auxiliary axiom,
and makes no assertion that \(\Kc{y}{x}\ge g(m)\). Likewise,
\(\Tx\nvdash R(y)\) expresses a failure of derivability. It gives no bound on
the descriptive complexity of \(y\) given \(x\).

\appendix
\section{Correspondence with the formal proof}\label{sec:lean}

The files \leanname{MonroeArticle.lean} and \leanname{Columns.lean} use
Lean~4.19.0 and its standard library. The object logic is encoded
explicitly. The joint theorem \leanname{rowsAndColumns} uses the same
theory, randomness predicate and verifier for both counts. The names
below are relative to \leanname{Monroe.Guarded}, except for the first
entry.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declarations\\
\midrule
Conjecture (both cases) & \leanname{Paper.V4With}\\
Lemma~\ref{lem:J} & \leanname{Access.hint\_true}, \leanname{Access.obtainLaw}\\
Lemma~\ref{lem:strongest} & \leanname{Trial.registered}\\
Lemma~\ref{lem:sparse} & \leanname{Trial.immune}, \leanname{Trial.choose}\\
Lemmas~\ref{lem:cross} and \ref{lem:rise} & \leanname{Trial.Setup.crossing}, \leanname{Trial.Setup.observed}\\
Truth and use of \eqref{eq:F} & \leanname{Tests.law\_true}, \leanname{Tests.specializeAt}\\
Randomness and \eqref{eq:asym} & \leanname{Access.outside}\\
Theorem~\ref{thm:main} & \leanname{standardCounterexample}, \leanname{commonTail}\\
Corollary~\ref{cor:failure} & \leanname{standardRefutation}\\
Proposition~\ref{prop:column} & \leanname{Columns.columnBound}\\
\bottomrule
\end{tabular}
\end{center}
Here \leanname{Paper} abbreviates
\leanname{Monroe.Arith.PR.Record.Paper}. The formulas used for tests
package several variables as one tuple. For example, \eqref{eq:J} uses
a code for \((z,t,s)\) and a separate equality test for \(z\).

The proof checker uses a fixed number of stacks and a polynomial
clock. Its acceptance tableau is the arithmetic proof predicate.
The formalization checks each rule, the binary serialization, the
computation predicate, and the specialization in \eqref{eq:inside}.
The theorem \leanname{standardCounterexample} takes a finite list of
closed \(\Sb\)-theorems to include literally and also gives the
schematic extension. The variant \leanname{withInduction} allows
any finite true arithmetic table.

For the built-in presentation, \leanname{commonTail} gives the
explicit upper bound
\[
         A_{m,y}+780000\bigl(2\lfloor\log_2(L+1)\rfloor+1\bigr).
\]
The coefficient is a coding bound, with no claim of optimality. For
every integer \(q\ge1\) it gives a cutoff \(N(q)\), independent of
\(H\), for which the same proofs \(\pi_L\) satisfy
\(\wc{\pi_L}^q\le 2^{pL}\) for every \(p\ge1\) and \(L\ge N(q)\).
For Proposition~\ref{prop:column} the formal statement bounds the length
of any duplicate-free list of helpers for one target. Taking the list
of all such helpers gives \eqref{eq:column}.


\end{document}